\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\leg}[1]{\left(\frac{#1}p\right)}
\usepackage{booktabs}
\allowdisplaybreaks[1]
\newcommand{\QQ}{\mathbb Q}

\title[Transfer matrices and Gauss transforms]{Transfer matrices, midpoint supercongruences and weighted sums for Ap\'ery-like sequences}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Transfer matrices, midpoint supercongruences and weighted sums for Ap\'ery-like sequences},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\vp}{v_p}
\newcommand{\R}{\Zp\langle x\rangle}
\newcommand{\G}{G^{(d)}}
\newcommand{\prf}[1]{\hyperref[#1]{Proof}}
\begin{document}
\begin{abstract}
For three binomial transforms of Gauss series we prove dilation modulo $p^{2r}$ and an inert two-step congruence modulo $p^{2r-1}$, including the exceptional prime three. A first derivative of the moment reduction is a derivative along the diagonal. This gives the required double zero without an a priori dilation theorem. For the fourth transform we compare Watson's and Whipple's sums to evaluate the midpoint modulo $p^3$. A separate polynomial identity reduces seven weighted sums of Z.-H. Sun to two adjacent sextic blocks. For those blocks we use a previously proposed crystalline comparison. A finite interpolation, a degree-two isogeny and a correction at a double zero give the four inert evaluations in Sun's discriminant minus four conjecture.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For $(d,B)=(2,16),(3,27),(4,64),(6,432)$, set $a=1/d$, $b=1-a$, $\delta=ab$. With rising factorials define
\[
 A(k)=B^k\frac{(a)_k(b)_k}{(k!)^2},\qquad
 w(n,k)=(-1)^k\binom nk B^{n-k}A(k),\qquad
 \G_n=\sum_{k=0}^n w(n,k).
\]
In this order $A(k)$ equals
\[
 \binom{2k}k^2,\quad \binom{2k}k\binom{3k}k,\quad
 \binom{2k}k\binom{4k}{2k},\quad
 \binom{3k}k\binom{6k}{3k},
\]
as follows by consecutive quotients. We suppress the superscript when $d$ is fixed. The signature two sequence is also $\sum_k\binom{2k}k^2\binom{2(n-k)}{n-k}4^{n-k}$ by Pfaff's transformation of the generating series below.

\begin{introtheorem}[{\cite[Conjecture 3.7]{Sun}}]\label{th:A}
For $d=3,4,6$, every odd prime $p$ and positive integers $m,r$,
\[
 G_{mp^r}\equiv G_{mp^{r-1}}\pmod {p^{2r}}.
\]
\end{introtheorem}
\begin{introtheorem}[{\cite[Conjecture 3.8]{Sun}}]\label{th:B}
Let $m$ be positive and odd, $p$ an odd prime and $n_j=(mp^j-1)/2$. For $r\ge2$,
\[
 G_{n_r}\equiv p^2 G_{n_{r-2}}\pmod {p^{2r-1}}
\]
if $d=3,\ p\equiv2\bmod3$, or $d=4,\ p\equiv5,7\bmod8$, or $d=6,\ p\equiv3\bmod4$.
\end{introtheorem}
\begin{introtheorem}[{\cite[Conjecture 5.1]{Sun26}}]\label{th:C}
For $d=2$, $p>3$ prime, $h=(p-1)/2$, $l=\lfloor h/2\rfloor$, $T=\binom hl^2$, and Euler numbers defined by $\operatorname{sech} z=\sum E_jz^j/j!$,
\[
 G_h\equiv
 \begin{cases}
  2^{p-1}T(1-p^2 E_{p-3}/6)&p\equiv1\bmod4,\\
  p^2/(3T)&p\equiv3\bmod4
 \end{cases}
 \pmod {p^3}.
\]
\end{introtheorem}
\begin{introtheorem}[{\cite[Conjecture 4.29, displays 3--9]{PMD}}]\label{th:D}
Let $p>3$ be prime and set
\[
 W_n=\sum_{j=0}^{\lfloor n/3\rfloor}(-3)^{n-3j}\binom n{3j}\frac{(3j)!}{(j!)^3}.
\]
Use the sextic block congruences of \cite[Theorem 28.1]{PM} at lengths one and two, whose geometric inputs are \cite{digit,blocks}. For each row of the table, if $p\nmid b$ then
\[
 \sum_{n=0}^{p-1}(An+C)\binom{2n}n W_n b^{-n}
 \equiv C p\leg{s}\pmod {p^2}.
\]
\[
\begin{array}{r|rrrrrrr}
 b&8&54&-44&-108&243&-972&-5292\\
 A&7&7&14&38&133&602&4154\\
 C&3&2&3&7&26&85&481\\
 s&-2&-3&-11&-3&-3&-3&-3
\end{array}
\]
\end{introtheorem}
The first display of \cite[Conjecture 4.29]{PMD} is due at the stated precision to Mao \cite[Theorem 1.1]{Mao}, following Guo's result modulo $p^3$ \cite{Guo}. The second is \cite[Theorem 27.1]{PM}. We give a polynomial transformation requiring the two adjacent sextic blocks for the seven remaining displays in \S\ref{weighted}. Its proof uses no geometric comparison. The evaluation of those blocks uses the cited preprints, so the status of Theorem~\ref{th:D} depends on those inputs.

\begin{introtheorem}[One term of {\cite[Conjecture 4.20(ii)]{PMD}}]\label{th:E}
If $p\equiv3\bmod4$ is prime, $p>3$, then
\[
 \leg{-3}\sum_{k=0}^{p-1}\frac{(6k)!}{(3k)!(k!)^3\,12^{3k}}
 \equiv \frac{5p^2}{12}\binom{(p-3)/2}{(p-3)/4}^{-2}\pmod{p^3}.
\]
\end{introtheorem}
\begin{introtheorem}[Remaining terms of {\cite[Conjecture 4.20(ii)]{PMD}}]\label{th:F}
Write $g_{4,k}=(4k)!/(k!)^4$, $g_{6,k}=(6k)!/((3k)!(k!)^3)$,
$S_d(B)=\sum_{k<p}g_{d,k}B^{-k}$ and $P(z)=\sum_{k<p}\binom{2k}k W_kz^k$. Use the regular digit and crystalline comparison of \cite{digit,blocks} and the polynomial identities of \cite[Section 26]{PM}. If $p>3$ is prime, $p\equiv3\bmod4$, $p\ne11$, then, with $K=\binom{(p-3)/2}{(p-3)/4}$,
\[
 \frac{121}{13}\leg{33} S_6(66^3)
 \equiv-3S_4(648)
 \equiv-\frac53\leg{-3}P(1/54)
 \equiv\frac{5p^2}{12K^2}\pmod {p^3}.
\]
\end{introtheorem}
Theorem~\ref{th:E} includes $p=11$ for its term separately and has an elementary proof in \S\ref{sextic}. Theorem~\ref{th:F} uses an isogeny of degree two and the correction to the truncated period on the cubic cover. Its preprint inputs are specified in \S\ref{last}. The split case (i) was covered by Sun and Ye \cite[Theorems 1.7 and 1.13]{SY} and \cite[Theorem 26.1]{PM}.

The first two proofs allow $p\mid m$. Sun gives a first dilation at $m=r=1$, $p>3$, in \cite[Lemma 5.1]{Sun26} and records earlier midpoint results before his Conjecture~5.1. The formal logarithm in \cite{Zheng} concerns signature two. Here the main issue for the inert classes is the second digit at each step after the first.

Our method uses the balanced factorial estimates, moment reduction and pole cancellation strategy of Blanco G\'omez \cite{BG,BG2} and \cite[Section 11 and Appendix A]{PM}. In \cite[Appendix A]{PM} a known scalar dilation supplies vanishing in the transfer matrix. We need to establish dilation itself. The moment derivative in Lemma~\ref{moment} and a diagonal evaluation remove this dependency. We give the details of the transfer argument, including the adjustments to convergence at three. The midpoint proof is independent.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\footnotesize,align=center,draw=citeblue!60,rounded corners,inner sep=4pt},>=Stealth]
\node (a) at (0,0) {Digit and moment\\estimates};
\node (b) at (3.45,0) {Pole cancellation\\and derivative};
\node (c) at (6.85,0) {Double zero\\Theorem~\ref{th:A}};
\node (d) at (10.1,0) {Centering\\Theorem~\ref{th:B}};
\node (e) at (3.45,-1.4) {Watson's sum};
\node (f) at (6.85,-1.4) {Whipple's sum};
\node (g) at (10.1,-1.4) {Theorem~\ref{th:C}};
\draw[->] (a)--(b);\draw[->](b)--(c);\draw[->](c)--(d);
\draw[->](e)--(f);\draw[->](f)--(g);
\node (h) at (0,-2.6) {Sextic blocks};
\node (i) at (3.45,-2.6) {Theorem~\ref{th:D}};
\node (j) at (6.85,-2.6) {Interpolation};
\node (k) at (10.1,-2.6) {Theorem~\ref{th:E}};
\draw[->](h)--(i);\draw[->](j)--(k);
\node (l) at (6.85,-3.6) {Isogeny and correction};
\node (m) at (10.1,-3.6) {Theorem~\ref{th:F}};
\draw[->](l)--(m);
\end{tikzpicture}
\end{center}
See \S\ref{regular} for the proof of Theorem~\ref{th:A} at good primes, \S\ref{center} for Theorem~\ref{th:B} there, \S\ref{three} for both exceptions and \S\ref{mid} for Theorem~\ref{th:C}.

\section{Recurrence and digit expansions}
Assume $d=3,4,6$ and $p\nmid 2B$ prime until \S\ref{three}. Put $c=B^2$, $C=c^{p-1}$, $Q(x)=2Bx(x+1)+B(1-\delta)$ and $G_{-1}=0$. Write
\[
 X(n)=\binom{G_n}{G_{n-1}},\quad
 L(x)=\begin{pmatrix} Q(x)/(x+1)^2&-cx^2/(x+1)^2\\1&0\end{pmatrix},
 \]\[M_j(x)=L(x+j-1)\dotsm L(x)
\]
with $M_0=I$. We have $X(n+j)=M_j(n)X(n)$ by \cite[Theorem 3.1]{Sun}. Indeed $f(z)=\sum G_nz^n=(1-Bz)^{-1}{}_2F_1(a,b;1;-Bz/(1-Bz))$. Substituting into the Gauss equation $t(1-t)F''+(1-2t)F'-\delta F=0$ gives $(\theta^2-z Q(\theta)+cz^2(\theta+1)^2)f=0$, $\theta=z\,d/dz$.

For a polynomial or convergent series $P$ set $[P]_n=\sum_{k=0}^n w(n,k)P(n,k)$. The following rational rows are used only away from their poles.
\begin{lemma}\label{moment}
There are rows $U_j(x)$ with $[k^j]_n=U_j(n)X(n)$ for $n\ge j$. They satisfy
\[
 U_0=(1,0),\quad U_1=x(1,-B),\quad
 U_j(0)=0\ (j>0),\quad U_j'(0)\binom10=0\ (j\ge2).
\]
For $j\ge1$ the denominator divides $\prod_{s=1}^{j-1}(x-s)$ with integral numerator of degree at most $2j-1$ over that denominator. The polynomial part is integral of degree at most $j$, and each residue for $j\ge2$ has valuation at least $-\vp((j-2)!)$.
\end{lemma}
\begin{proof}
Use $(n-k)\binom nk=n\binom{n-1}k$ for $U_1$. The summand ratio yields
\[
 \big[(k-x)(k+a)(k+b)(k+1)^i-k^{i+3}\big]_n=0,\qquad i\ge0.
\]
The leading term is $(i+1-x)k^{i+2}$, and all coefficients are affine in $x$. Solving for $U_{i+2}$ gives the denominator and degree by induction, using the common denominator through $x-i$ on the right. Monic division gives the polynomial part. At $s$ the residue denominator up to sign is $(s-1)!(j-1-s)!$. The constant term in $k$ is $-\delta x$, so all positive moments vanish at zero. Differentiating the first component there, the term $-\delta$ cancels the contribution $\delta$ of $U_1$, proving the derivative assertion inductively.
\end{proof}

\subsection{Balanced digits}
We use the restricted algebra over $\QQ_p$ of power series whose coefficients tend to zero, with valuation the infimum of the coefficient valuations. Let $Y=px,K=pk$, and for integral $0\le k\le x$ set
\[
 D(x,k)=w(px,pk)/w(x,k),\]\[
 W_i(x,k)=D(x,k)\sum_{j=0}^{p-1}
 \frac{(K-Y)_j(K+a)_j(K+b)_j}{(K+1)_j^3}(K+j)^i\quad(i=0,1).
\]
Splitting into blocks $pk+j$ (the last block has only one nonzero term) gives
\begin{equation}\label{block}
 [W_0]_n=G_{pn},\qquad [W_1]_n=pn(G_{pn}-BG_{pn-1}).
\end{equation}
\begin{lemma}\label{digit}
The series $D,W_i$ are restricted. For $x^{N-j}k^j$ the coefficients have valuation at least $N-\vp(N!)$ when $p\ge5$, and at least $N/20+j/2$ when $p=3$. They have valuation at least two for $N\ge2$. Moreover $D(0,0)=1$ and $D(x,x)$ has no linear term.
\end{lemma}
\begin{proof}
We include the estimate from \cite[Lemma A.1]{PM} to specify the change at three. For $F_i=\sum_{u=1}^{p-1}u^{-i}$ let
\[
 g(z)=\sum_{i\ge1}\frac{(-1)^{i-1}p^iF_i}{i} S_i(z),\qquad
 S_i(z)=\sum_{u=0}^{z-1}u^i
\]
using polynomial continuation. Summing a falling factorial of degree $j$ gives one of degree $j+1$ divided by $j+1$, so the integral falling factorial expansion proves restricted convergence. Separating multiples of $p$ gives $(pz)!=p^zz!((p-1)!)^z\exp g(z)$ by expanding the logarithm in the other factors. In $w(x,k)$ denote the factorial arguments by $\ell$ and their signed multiplicities by $m_\ell$, including $x,k,x-k$ from the binomial. Since $\sum m_\ell\ell=0$ and $p$ is odd,
\[
 D=\exp\left((x-k)\log(B^{p-1})+\sum m_\ell g(\ell)\right).
\]
Also $g$ is odd since $g(z+1)-g(z)=\log\prod_{u=1}^{p-1}(1+pz/u)$ is invariant under $z\mapsto-1-z$ by replacing $u$ by $p-u$. Induction on integer arguments and continuity suffice. Thus the linear term in the exponent comes solely from $B$.

For Bernoulli numbers $\mathcal B_i$ with $\mathcal B_1=-1/2$, $\vp(\mathcal B_i)\ge-1$: the power sum up to $p^r-1$ is divisible by $p^{r-1}$ by grouping the lifts modulo $p^{r-1}$ and induction. Division by $p^r$ and passage to the limit give the linear coefficient $\mathcal B_i$. For odd $s\ge3$ the power sum formula yields
\[
 [z^s]g=\frac{1}{s(s-1)}
 \sum_{i\ge s-1}(-1)^{i-1}p^i F_i\binom{i-1}{s-2}\mathcal B_{i+1-s}.
\]
Before division the terms $i\ge s$ have valuation at least $s$ and the first at least $s-1$, with an extra digit when $p-1\nmid s-1$ by summing in $\Fp$. Thus for $s<p$ the bound is $s$. At $s=p$ use $\sum m_\ell\ell^p\equiv0\bmod p$ by balance. For $s\ge p+2$ we have $\vp((s-2)!)\ge1$. Hence in all degrees the exponent has bound $s-\vp(s!)$. Exponentiation preserves it since for $\sum s r_s=N$ the integer $N!/\prod_s (s!)^{r_s}r_s!$ counts partitions into blocks of the prescribed sizes.

At $p=3$ we have $d=4$. The linear term has valuation at least two. In degree three $[z^3]g$ has valuation at least one, and the combination of cubes is
\[
 x^3-k^3-(x-k)^3+(4^3-2^3-2)k^3.
\]
The mixed coefficients are multiples of three and the pure $k^3$ coefficient is divisible by nine. Thus every degree-three term of the exponent has valuation at least two and at least $3/20+j/2+1/2$. For $s=5,7$ the bound $s-1-v_3(s(s-1))$ is respectively $4,5$. For odd $s\ge9$ this bound is at least $s-1-\log_3 s\ge11s/20+1/2$. The exponent therefore has valuation at least $N/20+j/2+1/2$ in every positive degree. For the $t$th power the additional $t/2$ absorbs $v_3(t!)$, and $2t-v_3(t!)\ge2$ preserves the separate two-digit estimate. The remaining rational factors in $W_i$ have valuation at least $N$ in degree $N$, since their denominator constants are units. This proves all assertions.
\end{proof}

\subsection{Two independent columns}
Put $\sigma=(-1)^{\lfloor p/d\rfloor}$. We have
\begin{equation}\label{luc}
 G_{pn+i}\equiv G_n G_i\pmod p\quad (0\le i<p),\qquad
 X(pn)\equiv\operatorname{diag}(1,\sigma)X(n)\pmod p\quad(n\ge1).
\end{equation}
In fact $A(pk+j)\equiv A(k)A(j)\bmod p$ by Lucas's theorem when $dj<p$. Otherwise the lowest floor difference in Legendre's formula is positive, as is seen from the respective functions $\lfloor3u\rfloor$, $\lfloor4u\rfloor-\lfloor2u\rfloor$, $\lfloor6u\rfloor-\lfloor3u\rfloor-\lfloor2u\rfloor$ at $u=j/p$. Every higher difference is nonnegative. Apply Lucas again to the transform. Finally with $t=\lfloor p/d\rfloor$ the pair $a,b$ reduces in some order to $-t,1+t$ as $p\equiv\pm1\bmod d$, so that
$G_{p-1}\equiv\sum_{j=0}^t(-t)_j(1+t)_j/(j!)^2=(-1)^t$ by Chu--Vandermonde.

\begin{lemma}\label{ind}
For $m_1=1$ and some $m_2\in\{2,3\}$ the matrices
$X_r=(X(m_1p^r),X(m_2p^r))$ have uniformly bounded inverses for $r\ge1$.
\end{lemma}
\begin{proof}
If $p\nmid\delta$ and both choices fail at $r=0$ modulo $p$, then $G_i\equiv u^i$ for $i=0,1,2,3$, $u=B(1-\delta)$. For $u=0$ this contradicts the recurrence at $1$. Otherwise $(x+1)^2u^2-Q(x)u+cx^2$ vanishes at $0,1,2$ in $\Fp$, impossible since its leading coefficient is $(u-B)^2\ne0$. Use \eqref{luc}.

For $(p,d)=(3,4),(5,6)$ all $G_n\equiv B^n\bmod p$, since $A(j)\equiv0$ for $1\le j<p$ and the digit law iterates. For $i=0,p-1$ the digit formula for $G_{pn+i}$ has weight
\[
 D(x,k) B^i\prod_{u=1}^i\frac{p x+u}{p(x-k)+u}
 \sum_{j=0}^{p-1}\frac{(K-Y-i)_j(K+a)_j(K+b)_j}{(K+1)_j^3}.
\]
This follows by first changing the top index and then shifting $pk$ by $j$. Modulo $p^2$ it has the form $G_i+p(\alpha_i x+\beta_i k)$ with integral coefficients by Lemma~\ref{digit}. Since $[k]_n\equiv0\bmod p$, this yields
$G_{pn+i}\equiv(G_i+p\alpha_i n)G_n\bmod p^2$. For $p\mid n$ use $i=0$ at $n$ and $i=p-1$ at $n-1$. The result for $X(pn)$ is multiplication of $X(n)$ modulo $p^2$ by a fixed diagonal unit matrix. Direct recurrence gives $(G_p,G_{p-1},G_{2p},G_{2p-1})$ congruent respectively to $(7,1,1,7)$ modulo nine and $(22,1,19,22)$ modulo twenty-five. Thus $m_2=2$ gives determinant valuation one at $r=1$ and every subsequent step.
\end{proof}

\section{Construction of the transfer and proof of Theorem A at good primes}\label{regular}
We adapt the cancellation argument of \cite[Appendix A]{PM}. The details matter because individual moment reductions have poles on the summation range. In the homogeneous part of degree $N$ of $W_i$ replace each $k^j$ by $U_j(x)$, obtaining a rational row $V_{i,N}$. Form a matrix
\[
 T_N(x)=\begin{pmatrix}V_{0,N}\\
 B^{-1}\big(V_{0,N}-V_{1,N}/(px)\big)\end{pmatrix}.
\]
It has only simple poles among $0,\ldots,N$ and its polynomial part and residues have valuation at least $\epsilon N-K_0$ for fixed $\epsilon>0$, $K_0$. Indeed, before division by $px$, Lemmas~\ref{moment} and \ref{digit} give at least $N/2$ for $p\ge5$ and $N/20$ at three, using $\vp((j-2)!)\le j/(p-1)$. Division loses at most $1+\log_p(N+1)$ by partial fractions. Importantly, the polynomial part of the first row is divisible by $p^2$ for every $N\ge2$, by monic polynomial division in Lemma~\ref{moment}.

\begin{proposition}\label{cancel}
All total residues at positive integers vanish. The sum $T$ of the polynomial parts and the possible principal part at zero satisfies
\begin{equation}\label{inter}
 T(x+1)L(x)=M_p(px)T(x).
\end{equation}
\end{proposition}
\begin{proof}
There is a constant $\eta>0$ such that
\[
 \sum_{0\le N\le n/2}T_N(n)X(n)=X(pn)+O(p^{\eta n})\qquad(n\to\infty).
\]
Here the error has valuation at least $\eta n$ for sufficiently large $n$. This follows from \eqref{block} by truncating \emph{before} reducing moments, since $w(n,k)$ is integral and $1/(pn)$ costs at most $1+\log_p n$ digits.

At any fixed integer $a\ge0$ expand each $T_N(a+x)$ as a formal Laurent series. Each coefficient can be summed over $N$ since expansion to order $k\ge0$ at a pole $b\ne a$ costs at most $(k+1)\log_p(N+a+1)$ digits. Call the formal sum $T_{[a]}$. At $x=m_i p^r$, $i=1,2$, this expansion through order $k$ represents the preceding partial sum of matrices with $n=a+x$, up to errors of valuation $(k+1)r-O_k(1)$ or higher. Indeed for $N\le p^r/2$ and large $r$ the geometric remainder for $1/(a+x-b)$ has valuation at least
\[
 (k+1)r-(k+2)\log_p(N+a+1).
\]
After multiplication by the residue the loss is bounded uniformly in $N$. The pole $b=a$ is exact, and polynomial remainders have no denominator loss. For $N>p^r/2$ the evaluations up to the cutoff lose at most $\log_p n$ at a pole, and truncated formal terms lose at most $(k+1)\log_p(N+a+1)+r$. Both losses are absorbed by the linear gain in $N$.

Now compare the expansions at $a$ and $a+1$ by the recurrence. The formal matrix
\[
 \big(T_{[a+1]}(x)L(a+x)-M_p(p(a+x))T_{[a]}(x)\big)M_a(x)
\]
annihilates $X(m_i p^r)$ at $x=m_i p^r$ to arbitrary asymptotic order. All rational factors here are regular at zero. If its initial term is $H_tx^t$, division by $x^t$ after truncation beyond order $t$ gives $H_t X_r\to0$. Lemma~\ref{ind} forces $H_t=0$, a contradiction. Since $M_a(x)$ is invertible over $\QQ_p((x))$, the formal intertwining relation follows.

Writing $R_a$ for the total residue at $a\ge1$ and taking residues successively gives
\[
 R_a=P_a R_1 Q_a^{-1},\qquad P_a=M_{p(a-1)}(p),\qquad Q_a=M_{a-1}(1).
\]
Only $N\ge a$ can contribute, so $\vp(R_a)\ge\epsilon a-K_0$. The determinants of $P_a,Q_a$ have norm $|a|_p^{-2}$ because $\det M_j(x)=c^jx^2/(x+j)^2$. For a fixed column $w$, $P_{p^r}w\to0$ implies $w=0$. In fact $P_aX(p)=X(pa)$ is bounded with a unit entry for $a=p^r$ by \eqref{luc}. Taking determinants with this column forces $w$ to be collinear with $X(p)$ and the unit entry then forces $w=0$.

Apply this to $w=R_1 X(1)$, since $P_aw=R_aX(a)$. Thus $R_1=zX(1)^\perp$ for some column $z$, where $(u,v)^{\mathsf t}$ has perpendicular row $(-v,u)$. Then
$R_a=(P_a z) X(a)^\perp/\det Q_a$. At $a=p^r$ the row has a unit entry, so the linear gain in $a$ despite the loss $2r$ implies $P_{p^r}z\to0$. Hence $z=0$. All positive residues cancel.

The same coefficient estimates justify regrouping every formal expansion by pole. The remaining expansions come from the restricted sum of polynomial parts and at most a pole at zero. Clearing denominators in the formal identity at zero proves \eqref{inter}.
\end{proof}

\begin{proposition}\label{transfer}
For $J=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$,
\begin{gather}
 T(n)X(n)=X(pn)\quad(n\ge0),\qquad T(0)=\operatorname{diag}(1,\sigma),\\
 T(x)=\sigma C^x J T(-x)J^{-1},\qquad \det T(x)=\sigma C^x,\label{reflect}\\
 T\in\operatorname{Mat}_2(\R),\qquad (1,0)T(x)-(1,0)\in p^2 x^2\R^2 .\label{double}
\end{gather}
\end{proposition}
\begin{proof}
The first row at zero is $(1,0)$ by $W_0(0,0)=1$ and Lemma~\ref{moment}, using the formal expansion at zero from Proposition~\ref{cancel}. In \eqref{inter} solve for $T(x+1)$. The second row of $M_p(px)$ is the first of $M_{p-1}(px)$, regular at $x=-1$. There $L(x)^{-1}$ is regular with zero first column. Thus $T$ extends at zero and $T_{21}(0)=0$. Write $T_{22}(0)=\kappa$. Iteration gives $T(n)X(n)=X(pn)$. At $n=p^r$ the second coordinates are units with quotient congruent to $\sigma$ modulo $p$ by \eqref{luc}. Taking the limit gives $\kappa\equiv\sigma\bmod p$.

Taking determinants in \eqref{inter} and using continuity on the nonnegative integers gives $\det T(x)=\kappa C^x$, with $C^x=\exp(x\log C)$. Direct multiplication gives $JL(-1-x)J^{-1}=cL(x)^{-1}$, and reversing the product gives $JM_p(-p-px)J^{-1}=c^p M_p(px)^{-1}$. Consequently $\kappa^{-1} C^x J T(-x)J^{-1}$ satisfies \eqref{inter} and agrees with $T$ on $X(0)$ at zero. The two agree on every $X(n)$ at $n$. As in Lemma~\ref{ind}, dividing their difference by the initial power of $x$ at $m_i p^r$ proves equality. Evaluation at zero gives $\kappa^2=1$, hence $\kappa=\sigma$.

For the crucial derivative, the second column on the left of \eqref{inter} is $O(x^2)$ at zero, and so is the second column of $M_p(px)$. Its first column at zero is $X(p)$, nonzero by \eqref{luc}. Thus $T_{12}'(0)=0$. For $T_{11}'(0)$ use the formal expansion at zero \emph{before} regrouping. By Lemma~\ref{moment} only the $x$ and $k$ monomials contribute and each has multiplier one. Hence
\[
 T_{11}'(0)=\left.\frac{d}{dx}W_0(x,x)\right|_{x=0}
 =\left.\frac{d}{dx}D(x,x)\right|_{x=0}=0 .
\]
Here $(K-Y)_j$ kills every digit $j>0$ on the diagonal. The degree-$N$ reduction has polynomial part of degree at most $N$, so coefficients of degree at least two are divisible by $p^2$ by the bound preceding Proposition~\ref{cancel}. Reflection gives integrality of the other row. This proves \eqref{double}.
\end{proof}
Taking $n=mp^{r-1}$ in \eqref{double} proves Theorem~\ref{th:A} for $p\nmid B$.

\section{Centering at the midpoint}\label{center}
Here $p\nmid B$. The sign $\sigma$ is negative precisely in the classes of Theorem~\ref{th:B}, by writing $p$ modulo $2d$ (for $d=6$ use $p\nmid6$). Put $h=(p-1)/2$, $t=x+1/2$, $y=px+h=pt-1/2$, and
\[
 D_1(x)=\begin{pmatrix}1&0\\-Q(x)/2&cx^2\end{pmatrix},\qquad
 Z(n)=D_1(n)X(n),\qquad D_0=\operatorname{diag}(1,-1).
\]
Following \cite[Section 11.6]{PM} define
\[
 F(t)=D_1(y)M_h(px)T(x)D_1(x)^{-1},\qquad V(t)=C^{-t/2}F(t).
\]
The second columns of $M_h(px)$ and the entry $T_{12}$ contain $p^2x^2$, by the first step of the recurrence and \eqref{double}. The factors $px+i$ for $1\le i\le h$ are units in the restricted ring. Thus $F,V$ are integral restricted with second columns divisible by $p^2$. In particular $Z(pn+h)=F(n+1/2)Z(n)$ even at $n=0$, by evaluating the identity after right multiplication by $D_1(x)$. Their first columns are constant modulo $p$ since \eqref{double} reduces the first column of $F$ modulo $p^2$ to that of $D_1(y)M_h(px)$.

Direct multiplication gives
\[
 L(-1-z)JL(z)=cJ,\qquad D_1(-1-z)JL(z)=D_0D_1(z).
\]
By \eqref{inter} and \eqref{reflect},
$T(-1-x)JL(x)=\sigma C^{-1-x}JM_p(px)T(x)$.
Pairing $h$ factors by the first identity gives
$M_h(-p-px)JM_p(px)=c^h JL(y)M_h(px)$.
Using the second identity at both ends yields
$F(-t)=\sigma c^h C^{-1-x}D_0F(t)D_0$. Now $c^h=B^{p-1}=C^{1/2}$ with the principal square root. Taking determinants and using $\det M_h(px)=c^h(px/y)^2$ proves
\[
 V(-t)=\sigma D_0V(t)D_0,\qquad \det V(t)=\sigma p^2.
\]
Hence for $\sigma=-1$ we have
\[
 V(t)=\begin{pmatrix}ptA_0(t)&p^2 b_0(t)\\d_0(t)&p^2t e_0(t)\end{pmatrix},
 \qquad b_0(0)d_0(0)=1
\]
with integral restricted entries after the indicated factors are removed, and $d_0$ constant modulo $p$. For $t_j=n_j+1/2=mp^j/2$ write $Z(n_j)=(u_j,w_j)^{\mathsf t}$. Induction from $Z(n_0)$ integral gives $\vp(u_j)\ge j$, $\vp(w_j)\ge\max(0,j-1)$ by the respective rows. Moreover
\[
 (1,0)\big(F(pt)F(t)-p^2 I\big)
 \in\big(p^3t\Zp\langle t\rangle,\ p^4t\Zp\langle t\rangle\big).
\]
Indeed $b_0(pt)d_0(t)-1$ and $C^{(p+1)t/2}-1$ are in $pt\Zp\langle t\rangle$, the diagonal product in the first entry contains $p^3t^2$, and each term in the second contains $p^4t$. Apply this row at $t=t_{r-2}$ to $Z(n_{r-2})$. The valuation is at least $2(r-2)+3=2r-1$, proving Theorem~\ref{th:B} at good primes.

\section{The bad prime three}\label{three}
For $d=3,6$ write $C_n=(-1)^n A(n)$ and $G_n=C_n R_n$. Reversing the summation order gives
\[
 R_n=\sum_{i=0}^n\binom ni(-d^2)^i
 \prod_{j=n-i+1}^n\frac{j^2}{(dj-1)(dj-d+1)}.
\]
All denominators displayed are units at three. For $i>0$ the summand has valuation at least $2i-v_3(i)+3v_3(n)$ using $\binom ni=(n/i)\binom{n-1}{i-1}$. Thus for $3^r\mid n$, $R_n,R_{n/3}$ both equal one modulo $3^{2r}$. For any positive $v\le u$, the quotient of $\binom{un}{vn}$ by $\binom{un/3}{vn/3}$ is
$\prod_{1\le j\le vn,\,3\nmid j}(1+(u-v)n/j)$.
The linear term is zero modulo $3^{2r}$ since the unit reciprocals sum to zero modulo $3^r$ in complete blocks by pairing opposite residues. This proves Theorem~\ref{th:A} by the two binomial products and preservation of sign.

For Theorem~\ref{th:B} only $d=6$ remains. Write $n=n_r$, $t=n_{r-1}$ and $s=n_{r-2}$. Legendre's formula in $(6n)!/((3n)!(2n)!n!)$ gives $v_3(C_n)$ equal to the ternary digit sum of $n$, at least $r$ because $n=3t+1$ at every step. Since $n\equiv s\bmod 3^{r-2}$ we have $R_n\equiv R_s\bmod 3^r$. Indeed extend the products to all $i$ using falling factorials (zero after the endpoint). The polynomial numerator and unit denominators vary by multiples of $3^{r-2}$, with $2i-v_3(i!)\ge2$ additional digits for $i>0$.

Put $U(j)=\prod_{1\le l\le j,\ 3\nmid l}l$. Separating the multiples of three in the factorials of $C_n$ and using $n=3t+1$ gives
\[
 \frac{C_n}{3C_t}=-2(2n-1)\frac{U(6n)}{U(3n)U(n)U(2n)}.
\]
For clarity, $C_n=(-12)^n W_n/(n!)^2$ with $W_n$ the product of odd units through $6n$. Removing the even units gives $W_n=U(6n)/(2^{2n}U(3n))$ and $W_t=U(2n)/(2^{n-t}U(n)(2n-1))$, which yields the identity.

For a direct reduction modulo $q=3^r$ let $\gamma(j)=(-1)^j U(j-1)$ on positive integers. It is periodic modulo $q$ with period $q$ because the unit product in each complete block is $-1$ by pairing inverses. Extend to all residues. Then $\gamma(0)=1$, and $\gamma(x+1)/\gamma(x)$ is $-x$ at units, $-1$ otherwise. Thus $\gamma(-2)=1/2$ and $\gamma(-1/2)=2\gamma(1/2)$ modulo $q$. Also $\gamma(1/2)^2=1$: for $s_0=(q-1)/2$ the first $s_0$ residues contain $3^{r-1}$ units, an odd number, so $-U(s_0)^2\equiv-1\bmod q$. Using $n\equiv-1/2\bmod q$, the quotient displayed above becomes
\[
 \frac{4\gamma(-2)}{\gamma(-1/2)\gamma(1/2)\gamma(0)}=1\pmod q.
\]
At $t$ one has the analogous congruence modulo $3^{r-1}$. Multiplication gives $C_n\equiv9 C_s\bmod 3^{2r-1}$ by the valuation of $C_n$. Combining with the estimate for $R_n$ completes Theorem~\ref{th:B}.

\section{Two summations at the midpoint and proof of Theorem C}\label{mid}
In this section $d=2$, $p>3$, and $h,l,T$ have the meanings in Theorem~\ref{th:C}. Write $H_j=\sum_{i=1}^j i^{-1}$, $H_j^{(2)}=\sum_{i=1}^j i^{-2}$. We use $H_h^{(2)}\equiv0\bmod p$ by doubling to the full nonzero field. Normalize the transform and introduce a companion terminating sum,
\[
 S=\frac{G_h}{16^h}={}_3F_2\left(\begin{matrix}-h,1/2,1/2\\1,1\end{matrix};1\right),
 \quad W={}_3F_2\left(\begin{matrix}-h,-h+p/3,-h+2p/3\\1-p/3,1+p/3\end{matrix};1\right).
\]
The point of the choice of $W$ is that the total shift in the two moving upper parameters is identical in the two sums. Thus the squared first-order term cancels in the comparison.

\subsection{Comparison to second order}
Put $b_k=(-1)^k\binom hk^3$ and
\[
 N=\sum_{k=0}^h b_k(H_h^{(2)}-H_{h-k}^{(2)}),\qquad
 L_2=\sum_{k=0}^h b_k H_k^{(2)} .
\]
The logarithm of $(-h+u)_k/(-h)_k$, for $u\in p\Zp$, equals
$-u(H_h-H_{h-k})-u^2(H_h^{(2)}-H_{h-k}^{(2)})/2\bmod p^3$ by expansion of the unit factors. The moving upper shifts are $(p/2,p/2)$ in $S$ and $(p/3,2p/3)$ in $W$. The difference of their sums of squares is $p^2/18$ in the order $W$ minus $S$. The reciprocal lower factors contribute $1+p^2H_k^{(2)}/9$ relative to the unshifted pair. Thus
\begin{equation}\label{diff}
 W-S\equiv p^2(-N/36+L_2/9)\pmod{p^3},\qquad
 N\equiv(-1)^{h+1}L_2\pmod p
\end{equation}
by reversing $k$.

\subsection{Whipple's coefficient}
Use Whipple's classical summation \cite[Section 1]{WK} in the form
\[
 {}_3F_2\left(\begin{matrix}-h,1+h,1/2\\1-z,1+z\end{matrix};1\right)
 =
 \frac{\pi\Gamma(1-z)\Gamma(1+z)}
 {\displaystyle\prod_{\pm}\Gamma((1-h\pm z)/2)\Gamma(1+h/2\pm z/2)} .
\]
All gamma evaluations here are ordinary complex identities that yield rational coefficients before reduction. The coefficient of $z^2$ on the left reduces to $L_2$ modulo $p$, since both remaining upper parameters reduce to $-h$ and all denominators through $h$ are units.

If $h=2l+1$, the two reciprocal gamma factors at $-l\pm z/2$ give coefficient $-(l!)^2/4$ in their product. Thus
\[
 L_2\equiv-\frac{\pi(l!)^2}{4\Gamma(l+3/2)^2}
 =-\frac{16^l}{h^2\binom{2l}l^2}\equiv-\frac4T\pmod p,
\]
using $16^l=2^{p-3}$ and $l+1\equiv1/4\bmod p$. If $h=2l$, the constant term equals $W_0^*=(1/2)_l^2/(l!)^2=T/2^{p-1}$. The quadratic coefficient divided by this constant is
\[
 \psi'(1)-\tfrac14\{\psi'(1/2-l)+\psi'(1+l)\}
 =\tfrac12 H_l^{(2)}-H_h^{(2)}
\]
where $\psi=(\log\Gamma)'$. Indeed $\psi'(z+1)=\psi'(z)-1/z^2$ and $\psi'(1/2)=3\psi'(1)$ by duplication. Therefore $L_2\equiv W_0^* H_l^{(2)}/2\bmod p$ in the even case.

\subsection{Watson's value and the Euler correction}
For $A=-h$, $D=-h+p/3$, $U=-h+2p/3$, the lower parameters of $W$ are $(1+A+D)/2$ and $2U$. Watson's summation \cite[Section 1]{WK} gives
\[
 W=\frac{\Gamma(1/2)\Gamma(U+1/2)\Gamma((1+A+D)/2)\Gamma(U+(1-A-D)/2)}
 {\Gamma((1+A)/2)\Gamma((1+D)/2)\Gamma(U+(1-A)/2)\Gamma(U+(1-D)/2)} .
\]
The excess $(1-A-D)/2+U$ is positive, and for odd $h$ only the first denominator factor has a pole. Thus $W=0$ for odd $h$, whence \eqref{diff} gives $S\equiv-p^2 L_2/12\equiv p^2/(3T)\bmod p^3$. As $16^h\equiv1\bmod p$, this proves the second case.

For $h=2l$, cancelling the gamma ratios by $\Gamma(v+l)/\Gamma(v)=(v)_l$ gives
\[
 W=\frac{(1/2)_l(1/2-p/2)_l}{(1-p/3)_l(1+p/6)_l}.
\]
Expand the factors of $W/W_0^*$, which are $1$ modulo $p$. The logarithm is
\[
 -p(H_h-2H_l/3)+p^2\big(7H_l^{(2)}/36-H_h^{(2)}/2\big)\pmod {p^3}.
\]
In fact $\sum_{j=1}^l(2j-1)^{-s}=H_h^{(s)}-2^{-s}H_l^{(s)}$ for $s=1,2$ with $H_h^{(1)}=H_h$. Reflecting these odd integers about $p$ gives
\[
 H_h-H_l/2
 =\sum_{j=l+1}^h\frac1{p-2j}
 \equiv-\tfrac12(H_h-H_l)-\tfrac p4(H_h^{(2)}-H_l^{(2)})\pmod {p^2}.
\]
Hence $H_h-2H_l/3\equiv pH_l^{(2)}/6\bmod p^2$ and $W/W_0^*\equiv1+p^2H_l^{(2)}/36\bmod p^3$. Substitution into \eqref{diff} now gives
\[
 S/W_0^*\equiv1-p^2 H_l^{(2)}/24\pmod {p^3}.
\]
For completeness let $\mathcal E_j(x)$ be generated by $2e^{xz}/(1+e^z)$. Its coefficients are integral at odd primes by the recurrence $\mathcal E_j(x+1)+\mathcal E_j(x)=2x^j$. For $s=p-3$ positive even, $\mathcal E_s(0)=0$ by parity and $\mathcal E_s(1/2)=2^{-s}E_s$. Since $h$ is even, telescoping gives
\[
 \tfrac12 H_l^{(2)}\equiv\sum_{k=1}^h(-1)^k k^s
 =\tfrac12\mathcal E_s(h+1)\equiv2 E_s\pmod p.
\]
The first congruence uses $H_h^{(2)}\equiv0\bmod p$. Multiplication by $16^h W_0^*=2^{p-1}T$ completes Theorem~\ref{th:C}.

\section{A two-block transformation for the weighted sums}\label{weighted}
Here $p>5$, $h=(p-1)/2$, $\theta=z\,d/dz$, and
\[
 y=1+12z,\quad x=z^3/y^3,\quad v=z^p,\quad \Delta=1+12v-y^p,\quad
 g_j=\frac{(6j)!}{(3j)!(j!)^3}.
\]
Put $D_0(x)=\sum_{j<p}g_jx^j$, $D_1(x)=\sum_{j<p}(g_{p+j}/g_p)x^j$, $E=D_1-D_0$. These symbols are local to this section. Let $P=\sum_{n<p}\binom{2n}n W_n z^n$.
\begin{lemma}\label{Wtrans}
In $(\Zp/p^2)[z,y^{-1}]$ one has
\begin{equation}\label{WT}
 P(z)\equiv y^h\{(1+\Delta/2)D_0(x)+2v E(x)\}\pmod {p^2}.
\end{equation}
\end{lemma}
\begin{proof}
Write $R$ for the right side. The coefficient of $x^j$ in $D_1$ equals
\[
 g_j\frac{\prod_{k=1}^{6j}(1+6p/k)}
 {\prod_{k=1}^{3j}(1+3p/k)\prod_{k=1}^j(1+p/k)^3}.
\]
Cancel the even factors of the first product against the first denominator. Among the odd factors, those with $p\mid k$ are indexed by $k=p,3p,5p$ when in range. Each is integral, and all other factors are $1$ modulo $p$. Legendre's formula gives $\vp(g_j)=\lfloor6j/p\rfloor-\lfloor3j/p\rfloor$ for $0\le j<p$, exactly the number of these odd multiples. Consequently $E\equiv0\bmod p$. Terms $j>h$ vanish modulo $p^2$. For $h/3<j\le h$ the sole odd multiple is $p$, so $[x^j]E\equiv6g_j\bmod p^2$. Hence their contribution to $R$ reduces to $g_j z^{3j} y^{h+p-3j}$ since $\Delta\equiv0\bmod p$. The other terms have $h-3j\ge0$. Thus $R$ is polynomial modulo $p^2$, of degree at most $p+h$.

Define two differential operators, with $\partial=x\,d/dx$,
\begin{align*}
 \mathcal L&=\theta^3+6z(2\theta+1)(3\theta^2+3\theta+1)
 +108z^2(\theta+1)(2\theta+1)(2\theta+3),\\
 \mathcal M&=\partial^3-1728x(\partial+1/6)(\partial+1/2)(\partial+5/6).
\end{align*}
The identity
$\mathcal L(y^{-1/2}D(x))=27 y^{-1/2}(\mathcal MD)(x)$
follows by replacing $\theta$ on the conjugated expression by $3\partial/y-6z/y$, differentiating the rational coefficients at each step. The defining sum for $W_n$ gives
\[
 \sum_{n\ge0}\binom{2n}n W_n z^n=y^{-1/2}\sum_{j\ge0}g_j x^j
\]
by summing $n\ge3j$ with the binomial series for $y^{-3j-1/2}$. It is annihilated by $\mathcal L$ by the factorial recurrence. Also $\mathcal LP\equiv0\bmod p^2$: the only possible terms are at $p$ and $p+1$, the former a multiple of $p^3$ by recurrence and the latter $108p(2p-1)(2p+1)\binom{2p-2}{p-1} W_{p-1}$.

For $U_0=y^{-1/2}D_0(x)$, $U_1=y^{-1/2}x^p D_1(x)$, one has $\mathcal L U_i\equiv0\bmod p^3$. Indeed the possible boundaries for $\mathcal M$ have indices $0,p,2p$ and contain cubes of their indices times integral coefficients, as $g_p$ is a unit. In formal series at $z=0$ write
\[
 R=A_0U_0+A_1U_1,\qquad
 A_0=y^{p/2}(3/2+4v-y^p/2),\quad A_1=2y^{7p/2}z^{-2p}.
\]
We use Laurent series for this calculation. Although second derivatives of a single factor $y^{p/2}$ need not vanish modulo $p^2$, the two terms cancel together. With $s=12z/y$,
\[
 \theta A_0+x^p\theta A_1
 =p y^{p/2}s\{3/4+9v-3y^p/4\}\equiv0\bmod p^2 .
\]
Both derivatives are divisible by $p$. Differentiating this congruence repeatedly gives the same cancellation for $\theta^i A_j$, $i=2,3$, since $\theta x^p$ contains $p$. Also $\theta^k U_1\equiv x^p\theta^k U_0\bmod p$ for all $k$. Leibniz's rule therefore gives $\mathcal LR\equiv0\bmod p^2$.

Below degree $p$ the expression for $R$ coincides with the full series for $W$ after multiplying its $n$th coefficient by $\binom{2n}n$, since
\[
 y^{p/2}(1+\Delta/2)\equiv(1+12v)^{1/2}\pmod{p^2}.
\]
This follows by squaring, using $\Delta^2\equiv0\bmod p^2$ and the unit sum of the two square roots at zero. At degree $p$ the correction is $6$ since $E(0)=0$. Now $W_p\equiv-3\bmod p^2$ by \cite[Theorem 1.1]{MZ}. We give the short argument using the cubic of \cite[Proposition 11.3]{PM}. Indeed $W_p$ is the coefficient of $(XYZ)^p$ in $(X^3+Y^3+Z^3-3XYZ)^p$. Factor the cubic over a ring containing a primitive cube root $\omega$ as $\prod_{j=0}^2(X+\omega^jY+\omega^{-j}Z)$. Any mixed term in a $p$th power is divisible by $p$, and a single mixed term with two pure ones cannot have the required exponents. The pure contribution is $-3$ since $p\nmid3$. Furthermore $\binom{2p}p\equiv2\bmod p^2$ by pairing reciprocals. Thus $[z^p]R=0$ modulo $p^2$. The polynomials $P,R$ agree through degree $p$, and the recurrence of $\mathcal L$ determines all remaining coefficients through $p+h$ since the leading factor $n^3$ is a unit there. This proves \eqref{WT}.
\end{proof}

\subsection{Evaluation of the two blocks}
For a row in Theorem~\ref{th:D} put $z=1/b$ after differentiation. First suppose $p>5$ and $p\nmid b(b+12)$. Define
\[
 a_*=3A/y,\qquad c_*=C-6Az/y,\qquad f(j)=c_*+a_* j .
\]
The parameters in the following table are from \cite[Section 28]{PM}. In each row $x=(b+12)^{-3}$, $f(j)=\lambda (Tj+V)$ and $Sy/s$ is a rational square.
\[
\begin{array}{r|r|rrr|r}
 b& b+12&T&V&S&\lambda\\\hline
 8&20&28&3&-5&3/10\\
 54&66&63&5&-33&3/11\\
 -44&-32&154&15&-2&3/8\\
 -108&-96&342&25&-6&3/8\\
 243&255&133&8&-255&243/85\\
 -972&-960&5418&263&-15&27/80\\
 -5292&-5280&261702&10177&-330&21/440
\end{array}
\]
All $\lambda$ are $p$-integral here. Let $\epsilon=\leg{S}$. By \cite[Theorem 28.1]{PM} the sum $\sum_{0\le k<pn} f(k)g_k x^k$ equals $p\epsilon\sum_{0\le k<n} f(k)g_k x^k$ modulo $p^3$ for $n=1,2$. These are the only arithmetic inputs to this step. Thus
\begin{align*}
 f(\partial)D_0&\equiv p\epsilon c_* \pmod{p^2},\\
 f(\partial)D_1+p a_* D_1&\equiv p\epsilon(c_*+a_*) \pmod{p^2}.
\end{align*}
For the second, subtract the two blocks and divide by $g_p x^p$, using $g_p\equiv g_1\bmod p$ by Lucas's theorem and $x^p\equiv x\bmod p$.

Apply $C+A\theta$ to \eqref{WT}, using $\theta x=3x/y$ and $\theta\Delta=p(12v-s_0y^p)$ with $s_0=12z/y$. Since $E\equiv\Delta\equiv0\bmod p$ the result is
\[
 y^{-h}(C+A\theta)P
 \equiv(1+\Delta/2)f(\partial)D_0+2v f(\partial)E
       +\frac{6pAz}{y}D_0\pmod {p^2}.
\]
Indeed the extra coefficient from differentiating the prefactor and $\Delta$ is $pA(s_0+12v-s_0 y^p)/2\equiv6pAz/y\bmod p^2$ since $v\equiv z\bmod p$. The second block gives $f(\partial)E\equiv p a_*(\epsilon-D_0)\bmod p^2$. The terms involving $p D_0$ cancel, leaving $p\epsilon(c_*+2za_*)=p\epsilon C$. Multiplication by $y^h\equiv\leg{y}\bmod p$ proves the result since $Sy/s$ is a square.

For the remaining finite cases $p=5$ or $p\mid b+12$ with $p>3$, $p\nmid b$, direct substitution gives the following residues of the left side modulo $p^2$. The table is reproducible by the defining finite sum in Theorem~\ref{th:D}.
\[
\begin{array}{r|rrrrrrr}
 b&8&54&-44&-108&243&-972&-5292\\
 p=5 &10&15&15&15&20&0&20\\
 p=11 &-&99&-&-&-&-&33\\
 p=17 &-&-&-&-&136&-&-
\end{array}
\]
A dash means that no exceptional evaluation is needed. For each entry one may initialize $R=0$ and for $0\le n<p$ add $(An+C)\binom{2n}n b^{-n}$ times the inner sum in Theorem~\ref{th:D}, reducing modulo $p^2$ after each addition. Each entry agrees with $Cp\leg{s}$. This proves Theorem~\ref{th:D}.

\section{The sextic endpoint at the branch value}\label{sextic}
We prove Theorem~\ref{th:E} by an interpolation in a moving upper parameter. Let $h=(p-1)/2=2l+1$ and $m=\lfloor p/6\rfloor=2r+1$. Define the polynomial
\[
 F(a)=\sum_{k=0}^{p-1}\frac{(a)_k(1-a)_k(1/2)_k}{(k!)^3}\in\Zp[a].
\]
The left side of the theorem is $\leg{-3} F(1/6)$. There are two exact roots $-m$ and $p-m$. Indeed if $t$ is odd with $1\le t\le p-2$, $F(-t)=0$: the functional $X^k\mapsto (1/2)_k/k!$ is invariant under $X\mapsto1-X$ by Chu--Vandermonde. The polynomial $\;{}_2F_1(-t,1+t;1;X)$ changes sign under this involution since it is the Legendre polynomial $P_t(1-2X)$, also immediate from Rodrigues' derivative formula. Now use $F(a)=F(1-a)$ and the odd index $p-1-m$ for the second root.

Modulo $p$, as polynomials in $a$,
\begin{equation}\label{polyF}
 F(a)\equiv\sum_{k=0}^{h}
 \frac{(a)_k(1-a)_k(-h)_k}{(k!)^2(-2h)_k}
 =\frac{\prod_{j=0}^{h-1}(a+2j+1)(2j+2-a)}{(2h)!}.
\end{equation}
Here $-h\equiv1/2$ and $-2h\equiv1\bmod p$. The equality is over the rationals. To prove it, the functional $X^k\mapsto(-h)_k/(-2h)_k$ through degree $2h$ is likewise invariant under reflection by Chu--Vandermonde and zero for $h<k\le2h$. The polynomial therefore vanishes at $a=-t,1+t$ for all odd $1\le t\le2h-1$. These $2h$ distinct roots and its value one at zero determine the product.

Modulo $p$ the second set of factors in the product is the negative of the first in reverse order. As $(2h)!\equiv-1$ and $h$ is odd, division by the two monic factors for the exact roots gives
\[
 \left.\frac{F(a)}{(a+m)(a+m-p)}\right|_{a=-m}
 \equiv 4^{h-1}\{r!(h-1-r)!\}^2\pmod p .
\]
For $p\equiv7\bmod12$ evaluate $F$ at $a=1/6$, and for $p\equiv11\bmod12$ at $a=5/6$. In both cases $a+m$ is $p/6$ or $5p/6$ respectively, so the product of the two removed factors is $-5p^2/36$.

It remains to simplify the factorial ratio. On $\Fp$ put $\gamma(0)=1$ and $\gamma(j)=(-1)^j(j-1)!$ for $1\le j<p$. Wilson's theorem gives $\gamma(x+1)/\gamma(x)=-x$ for $x\ne0$ and $-1$ for $x=0$, as well as $\gamma(x)^2\gamma(1-x)^2=1$. Set
\[
 R(x)=\frac{\gamma(x)\gamma(x+1/3)\gamma(x+2/3)}{\gamma(3x)}.
\]
The ratio $R(x+1/3)/R(x)$ equals $1/3$ except at zero, where it equals one. Since $3(1/12)=1/4=l+1$ in $\Fp$, iteration from zero gives $R(1/12)^2=3^{-2l}$ by $R(0)^2=1$. The residues $r+1,h-r$ equal $1/12,5/12$ in some order. Reflecting $3/4$ to $1/4$ gives
\[
 \left(\frac{r!(h-1-r)!}{(l!)^2}\right)^2=3^{-2l}
 =3\leg3=-3\leg{-3}\quad\text{in }\Fp .
\]
Finally $4^{h-1}((h-1)!)^2=1$ in $\Fp$ using $(h!)^2=1$ by Wilson. Substituting into the quotient evaluation proves Theorem~\ref{th:E}.

\section{The three remaining inert evaluations}\label{last}
We prove Theorem~\ref{th:F}. At $p=7$ the defining sums $S_6(66^3),S_4(648),P(1/54)$ give $49,196,147$ modulo $343$, respectively, by substitution. Henceforth $p\equiv3\bmod4$, $p>11$, and $h=(p-1)/2=2l+1$, $K=\binom{2l}l$. All parameters used in this section are regular at such primes.

\subsection{The comparison used}
We first specify the inputs from \cite[Proposition 4.1, Lemmas 6.1, 6.3, 6.4, 8.1 and 8.6]{digit}, \cite[Proposition 5.1]{blocks} and \cite[Sections 12.3 and 28.3]{PM}. Write $N=256,1728$ for $d=4,6$ respectively, $a=1/d$, $c=a(1-a)$, $Z=Nw=4\tau(1-\tau)$, $t=1-2\tau$, $R=Z/(1-Z)$, and $\partial=w\,d/dw$. Assume $w,1-Z$ are units. With
\[
 \mathcal M_d=\partial^3-Z(\partial+1/2)(\partial+a)(\partial+1-a)
\]
let $M_d(w)$ be the companion matrix in the order $1,\partial,\partial^2$ and $\Pi_d(u,w)$ transport solution jets from $w$ to $u$ within a residue disc. We use the digit matrix $F_d(w)$ with
\[
 \partial F_d=M_d(w)F_d-p F_d M_d(w^p).
\]
In the fibre the closed matrix $\mathcal F_d=F_d(w)\Pi_d(w^p,w)$ acts on \emph{rows} as a scalar times inverse crystalline Frobenius on the symmetric square. Its Gram multiplier is $p^2$. The frame is $e_i=\nabla_\partial^i(\eta^2)$, $0\le i\le2$, for the elliptic models below with $\eta=dX/Y$. We need the comparison up to scalar and the Gram multiplier, so no independent choice of sign of the crystalline scalar is required. Conjugate sheets are taken by the residue-field Frobenius on $t$.

Here are the precisions in this application. Row $i$ of $F_d$ modulo $p^3$ consists of coefficients of degrees $0,1,2$ in $u$ of
\[
 \sum_{k=0}^{p-1} w^k(pu+k)^i \Phi_k(u),\qquad
 \Phi_k(n)=g_{d,pn+k}/g_{d,n}\quad(n\ge0).
\]
Indeed, by the digit estimates in \cite[Section 2]{digit} the zero digit belongs to $1+p^3 u\Zp\langle u\rangle$ and degree $j$ in $\Phi_k/\Phi_0$ has valuation at least $j$. The regular remainder is integral and fixes polynomials of degree at most two. Thus all omitted coefficients vanish modulo $p^3$, columns $0,1,2$ have valuations at least $0,1,2$, and the matrix is polynomial in $w$ at this precision. In the first column of $\Pi_d(w^p,w)$ the entries have orders $(1+O(p^3),O(p^2),O(p))$ since the initial solution has value one and first two derivatives zero. This follows also by Taylor expansion with integral iterated derivatives and $j-\vp(j!)\ge3$ for $j\ge3$. Consequently
\begin{equation}\label{closedcol}
 (\mathcal F_d)_{i0}\equiv \partial^i D(w)\pmod {p^3},
 \qquad D(w)=\sum_{k<p}g_{d,k}w^k .
\end{equation}
These are the column estimates of \cite[(M3)]{PM}. The last column of the closed matrix remains divisible by $p^2$ since the last column of the transport has orders $(O(p^2),O(p),1+O(p))$.

\subsection{A common isogeny}
Work with the short cubic $Y^2=f(X)=X^3+P_0X+Q_0$. For $d=4$ take $w=1/648$, $\tau=1/9$, $t=7/9$ and translate $Y^2=x^3+x^2+\tau x/4$ by $X=x+1/3$. For $d=6$ take $w=1/66^3$, $t^2=1323/1331$, and use $Y^2=x^3+x^2/4-\tau/432$ with $X=x+1/12$. At these values the parameters are
\[
\begin{array}{c|cc|cc|cc}
 d &P_0&Q_0&u&v& k^2&\ell\\\hline
 4&-11/36&7/108&-5/28&1/(2t)&-1/6&-1/14\\
 6&-1/48&t/864&-1/12&1/t&-11t/252&-5/126
\end{array}
\]
Here $\nabla_\partial\eta=(u+vX)\eta$. To check this, before specializing take $P_0=\tau/4-1/3$, $Q_0=2/27-\tau/12$ at $d=4$ and the displayed $P_0,Q_0$ at $d=6$. Subtracting an exact differential $d((A+BX+CX^2)/Y)$ reduces the derivative to the two linear equations
\[
 4P_0u-6Q_0v=-\partial P_0,\qquad
 6Q_0u+4P_0^2v/3=-\partial Q_0,\qquad
 \partial\tau=\tau(1-\tau)/t.
\]
These give the table.

Start from $y_0^2=x_0^3-x_0$ and write $s=x_0-1$. Then $y_0^2=s(s^2+3s+2)$. Put
\[
 U=s+3+2/s,\qquad V=(1-2/s^2)y_0.
\]
Substitution gives $V^2=U(U^2-6U+1)=(U-2)^3-11(U-2)-14$ and $dU/V=dx_0/y_0=\eta_0$. The map has degree two. Scaling $X=k^2(U-2)$, $Y=k^3 V$ gives exactly the models in the table. The pullback of $\eta$ is $\eta_0/k$, and the pullback of $X\eta$ equals $k(2x_0-1)\eta_0$ modulo exact differentials because $2d(y_0/s)=(s-2/s)\eta_0$. Thus for $\ell=u-vk^2$ the classes $\eta$ and $\nu=\nabla_\partial\eta-\ell\eta$ pull back to the lines of $\eta_0,x_0\eta_0$, respectively. These two lines have opposite eigenvalues under $(x_0,y_0)\mapsto(-x_0,iy_0)$, namely $i,-i$. The curves and maps have good reduction over an unramified extension. Functoriality through the separable isogeny therefore exchanges the two lines under crystalline Frobenius from the conjugate fibre, since $i^p=-i$. This argument applies also when the sign of $t$ changes.

Set $H=\eta^2$, $L=\eta\nu$, $J=\nu^2$. The Gauss equation $\nabla_\partial^2\eta=R(\nabla_\partial\eta/2+c\eta/4)$ from \cite[Lemma 6.3]{digit} gives
\[
 H=(1,0,0),\quad L=(-\ell,1/2,0),\qquad
 J=(\ell^2-cR/4,-\ell-R/4,1/2).
\]
In this frame the closed inverse comparison interchanges $H,J$ and preserves $L$. The product of the two exchanged coefficients equals the square of the mixed coefficient, by taking the symmetric square. This square is $p^2$ by the Gram identity since $L$ has nonzero squared length and the same coordinates and form on the conjugate sheet. Hence
\begin{equation}\label{swap}
 H\mathcal F_d=p^2 J/\beta_d,\qquad J\mathcal F_d=\beta_d H
\end{equation}
for a unit $\beta_d$. Indeed the second relation gives integrality and the last column bound in the first gives integrality of $1/\beta_d$.

\subsection{Computing the two units}
Write $A=[X^{p-1}]f^h$, $B=[X^{p-2}]f^h$ in characteristic $p$. We claim
\begin{equation}\label{beta}
 D(w)\equiv A^2,\qquad \partial A=u A+vB,\qquad
 \beta_d\equiv (v B)^2\pmod p
\end{equation}
at these points, where the first two identities hold in the parameter before evaluation. Translation does not change $A$, since the higher powers through $3h$ have coefficient at $p-1$ divisible by $p$ after any translation, by Lucas. In the long models direct expansion gives respectively
\[
 \sum_j\binom h{2j}\binom{2j}j(\tau/4)^j,\qquad
 4^{-h}\sum_j\binom h{3j}\binom{3j}j(-64\tau/432)^j.
\]
Each is the Gauss series with parameters $a,1-a;1$ truncated below $p$ modulo $p$, by consecutive coefficients with $h\equiv-1/2$. Its square equals the series with coefficients $g_{d,j}$ in $w=4\tau(1-\tau)/N$ by the Gauss equation above and equality of constant terms. This last identity is applied first in characteristic zero and through degree $p-1$ in $\tau$, after which both reduced polynomials have degree below $p$ by the displayed expansions and the factorial valuations. This proves $D=A^2$. For the derivative, multiply the exact-differential reduction for $\nabla_\partial\eta$ by $Y^p$ in characteristic $p$. The exact term becomes a polynomial derivative since $d(Y^p)=0$ and has zero coefficient at $X^{p-1}$. This proves the second identity. The first row in \eqref{swap} gives $A=0$ at the point by \eqref{closedcol}. Thus $\partial D=0$ there modulo $p$ and $\partial^2 D=2(vB)^2$. Apply the second row identity of \eqref{swap} to column zero to obtain the assertion about $\beta_d$.

For an explicit computation of $B$, the Cartier operator sends $\eta,X\eta$ to $A^{1/p}\eta,B^{1/p}\eta$ respectively. This follows by writing $1/Y=f^h/Y^p$ and extracting exponents congruent to $p-1\bmod p$ (the degree is below $2p-1$). For the original curve $y_0^2=x_0^3-x_0$ the corresponding coefficients are zero and $B_0=(-1)^{l+1}\binom hl$. For the unscaled quotient in coordinate $U-2$ they are zero and $2B_0$, because Cartier commutes with the separable pullback, kills exact differentials, and $(U-2)dU/V$ pulls back to $(2x_0-1)\eta_0$ modulo exact differentials. Equivalently these rules follow by decomposing a differential in the separating coordinate $U$ as $\sum_{j=0}^{p-1}b_j^p U^j dU$ and retaining $b_{p-1}dU$. Scaling by $k$ multiplies the coefficient $B$ by $k^{p+1}$ by direct substitution in $f^h$. As $B_0^2=4K^2$ modulo $p$, we obtain
\begin{equation}\label{units}
 \beta_4\equiv\frac{K^2}{9t^2},\qquad
 \beta_6\equiv\leg{33}\frac{K^2}{33t^2}\pmod p.
\end{equation}
Here $k^4=1/36,1/528$ respectively and each $t$ has its own table value. Substituting the first coordinate of $J$ into \eqref{swap} gives
\[
 S_4(648)\equiv-\frac{5p^2}{36K^2},\qquad
 S_6(66^3)\equiv\leg{33}\frac{65p^2}{1452K^2}\pmod{p^3}.
\]
For clarity, $9t^2(\ell^2-3R/64)=-5/36$ in the first row and $33t^2(\ell^2-5R/144)=65/1452$ in the second.

\subsection{A closed column on the cubic cover}
Return to $z$, $y=1+12z$, $x=z^3/y^3$, $v=z^p$, $\Delta=1+12v-y^p$ of \S\ref{weighted}. In this subsection $v$ denotes $z^p$ only. We work with the sextic matrix. The gauge $G(z)$ maps the jet of a solution $D$ of $\mathcal M_6$ at $x$ to the jet, with respect to $\theta$, of $y^{-1/2}D(x)$ at $z$. This gives the companion system for $\mathcal L$ by the substitution in Lemma~\ref{Wtrans}. With $e=(1,0,0)^{\mathsf t}$ direct differentiation gives
\[
 e^{\mathsf t}G(z)=y^{-1/2}e^{\mathsf t},\qquad
 G(z)^{-1}e=y^{1/2}
 \begin{pmatrix}1\\2z\\2zy/3+4z^2\end{pmatrix}.
\]
Indeed $\partial=(y/3)\theta$ on pulled-back functions. Set $x_v=v^3/(1+12v)^3$ and form
\[
 B(z)=G(z) F_6(x)\Pi_6(x^p,x_v)G(v)^{-1},\qquad Q(z)=B(z)_{00}.
\]
The scalar from the square roots is always understood as
$y^h(1+\Delta/y^p)^{1/2}$, the branch from the origin. Modulo $p^3$ the entries are rational, regular at zero and at $z_0=1/54$. In detail, $x^p/x_v=(1+\Delta/y^p)^3$ differs from one by a multiple of $p$. Taylor transport in the relative increment $(x^p-x_v)/x_v$ has integral derivatives away from $1-1728x_v=0$ modulo $p$, since the system in $u=w/x_v$ has matrix $M_6(ux_v)/u$ at $u=1$. Terms from order three on vanish modulo $p^3$. This also works near zero as a formal series, and at $z_0$ the units $y$ and $1-1728x$ ensure regularity. For the digit factor one uses the polynomial description preceding \eqref{closedcol}. Both gauges are triangular with unit diagonal up to units of the coefficient ring, and the transport above the diagonal in position $(i,j)$ for $j>i$ is divisible by $p^{j-i}$ by the companion shape. Hence column $j$ of $B$ is divisible by $p^j$.

Let $M_W$ be the companion of $\mathcal L$. Horizontality and the chain rule give
\[
 \theta B=M_W(z) B-p B M_W(v).
\]
Indeed transport differentiates at the left endpoint by the companion, at the right by its negative on the right. The two terms at $x^p$ cancel, and the two gauge derivatives give the indicated companions. The first column of $M_W(v)$ is supported only in its bottom entry. Thus column zero of $B$ gives a solution jet modulo $p^3$ and $\mathcal LQ\equiv0\bmod p^3$.

We compute $Q$ first modulo $p^2$. In row zero of $F_6(x)$ the first two entries are $D_0$ and $E$ of Lemma~\ref{Wtrans} at this precision. For the latter, evaluate the digit series at $u=1$ and $u=0$, then subtract. This works since $g_p/g_1\equiv1\bmod p^2$ by cancelling multiples of $p$ in the factorials, or by applying the binomial block argument of \S\ref{three} to each of the three binomial factors. The transport in row zero has linear correction $(0,3\Delta/y^p,0)$ modulo $p^2$. Thus
\[
 Q\equiv y^h\left\{D_0\left(1+\frac{\Delta}{2y^p}
       +\frac{6v\Delta}{y^p}\right)+2v E\right\}
 \equiv P\pmod{p^2}
\]
by Lemma~\ref{Wtrans}, as $1+12v\equiv y^p\bmod p$.

At $z_0$ put $y_0^*=1+12z_0=11/9$ and $\chi=\leg{11}$. Then $x=1/66^3$. Transport from $x_v$ to $x$ changes the right factor by $O(p)$, and the first row of $\mathcal F_6$ is divisible by $p^2$ by \eqref{swap}. The square-root ratio reduces to $\chi$. Consequently
\begin{align}
 Q(z_0)&\equiv
 \frac{\chi p^2}{\beta_6}
 \left(\ell^2-\frac{5R}{144}+2z_0(-\ell-R/4)+z_0 y_0^*/3+2z_0^2\right)
 \notag\\
 &\equiv-\leg{-3}\frac{13p^2}{36K^2}\pmod{p^3}.
 \label{q0}
\end{align}
In fact the parentheses times $33t^2$ equal $13/36$, and $\chi\leg{33}=\leg3=-\leg{-3}$ for these primes.

\subsection{The correction at an inert zero}
One must still account for the difference between the closed column and the truncated sum. We use the following polynomial identities from \cite[Sections 26.3--26.4 and proof of Theorem 26.1]{PM}, which precede the ordinary specialization there. Let $\epsilon=\leg{-3}$, $A_*=1+36z+432z^2$ and $I$ act on polynomials of degree at most $h$ by dividing coefficient $j$ by $j+1$. Over $\Fp$ the companion $S$ of that reference satisfies
\[
 \mathcal L S=6z,\qquad
 \mathcal K(P,S)=6z I P-12\epsilon z^p,\qquad
 (I P)(z_0)=2P(z_0),
\]
where $P$ is taken modulo $p$ and
\begin{align*}
 \mathcal K(f,g)
 &=A_*(f\theta^2g+g\theta^2 f-\theta f\,\theta g)
 +\tfrac12(\theta A_*)\theta(fg)+(12z+324z^2)fg .
\end{align*}
For precision about the source, $S=\sum_{n=0}^h\binom{2n}n (U_{p-3}W_n+3v_n)z^n$ with $v_0=0$, $v_1=1$ and the same recurrence as $W_n$ for positive indices, and $U_0=1$, $U_j=-2\sum_{1\le k\le j/2}\binom j{2k}U_{j-2k}$ for positive even $j$. The primitive evaluation is equation (26.7) there. The identities hold without a splitting hypothesis. In particular we do not use the ordinary conclusion about $S(z_0)$.

For any integral lift of $S$, define $P^*=P-18\epsilon p^2 z^p S$. Then $\mathcal L P^*\equiv0\bmod p^3$. Indeed the only boundary term of $\mathcal LP$ modulo $p^3$ is $108\epsilon p^2 z^{p+1}$ since $\binom{2p-2}{p-1}/p\equiv-1$ and $W_{p-1}\equiv\epsilon\bmod p$ by \cite[Section 26]{PM}. The term involving $S$ cancels it because $\theta z^p\equiv0\bmod p$.

Now $D_*=(Q-P^*)/p^2\bmod p$ is rational, regular at zero and $z_0$, and solves $\mathcal L D_*=0$ in characteristic $p$. Its Taylor series at zero equals $P(z)$ times a series in $z^p$. To see this, subtract successive multiples of $z^{jp}P(z)$ to match each coefficient at a multiple of $p$, starting at zero. Each intermediate coefficient is forced by the recurrence since $n^3$ is invertible for $p\nmid n$. Thus $\theta(D_*/P)=0$ identically as a rational function, and $D_*/P$ belongs to $\Fp(z^p)$. By Lemma~\ref{Wtrans} at the first digit and \eqref{beta},
\[
 P(z_0)=\theta P(z_0)=0,\qquad
 \theta^2P(z_0)=\frac{18\chi\beta_6}{(y_0^*)^2}\ne0
 \quad\text{in }\Fp .
\]
Indeed $P\equiv y^h D(x)$ and $\theta x=3x/y$. Thus the zero has order two. Any pole of $D_*/P$ has order divisible by $p$, and $D_*$ is regular here. It follows that $D_*(z_0)=0$, giving $Q(z_0)\equiv P^*(z_0)\bmod p^3$.

Finally the pairing gives
\[
 A_*(z_0)\theta^2P(z_0) S(z_0)=-12\epsilon z_0
 \quad\text{in }\Fp .
\]
Using $A_*(z_0)=49/27$ and \eqref{units}, we obtain
\[
 P(z_0)-Q(z_0)\equiv18\epsilon p^2 z_0 S(z_0)
 \equiv-\frac{12p^2 z_0^2 (y_0^*)^2}{A_*(z_0)\chi\beta_6}
 \equiv \frac{\epsilon p^2}{9K^2}\pmod {p^3}.
\]
Adding \eqref{q0} proves $P(z_0)\equiv-\epsilon p^2/(4K^2)\bmod p^3$, completing Theorem~\ref{th:F}.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R3}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The accompanying \texttt{XIII\_check.py} uses Python integers and rational arithmetic. Run \texttt{python -B XIII\_check.py} with assertions enabled. The script checks the defining transform against the recurrence, tests both prime-power statements including multipliers divisible by the prime and both bad signatures, and compares the terminating sums, the Whipple coefficient and the two final midpoint cases. It also tests the polynomial transformation coefficientwise through $71$, both block lengths and the weighted sums through $251$, and reproduces the ten exceptional entries. The independent sextic endpoint, the other three inert values and the two regular second derivatives are tested through $401$ with their respective prime exclusions. Its output gives the bounds and counts. These tests are independent checks of the formulas. The exceptional-prime calculations use exactly the cases identified in the proofs. In an independent CUDA run, \path{inert85.py} and \path{inert85.cu} evaluated the four sums in Conjecture~4.20(ii) for all 3,036 eligible primes up to 60,000 on a GeForce RTX 3050 6GB Laptop GPU. The receipt in \path{inert85.json} records the digest. Each of the first 27 rows was checked against the defining sums in Python. The GPU run supplies finite evidence only.
\subsection*{Provenance statement}
ChatGPT and Codex assisted with derivation, testing, bibliography and drafting. Independent human review is pending. No formal verification or absolute priority claim is made.

\end{document}